\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=23pt,headsep=8mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,microtype,array}
\usepackage{xcolor,fancyhdr}
\usepackage[hypertexnames=false,unicode]{hyperref}
\definecolor{darkink}{HTML}{142E42}
\definecolor{tealink}{HTML}{00665F}
\definecolor{slateink}{HTML}{415C70}
\definecolor{lightrule}{HTML}{A9BDBE}
\colorlet{navy}{darkink}\colorlet{ink}{darkink}
\colorlet{greenblue}{tealink}\colorlet{accent}{tealink}
\colorlet{hair}{lightrule}\colorlet{rulec}{lightrule}
\colorlet{muted}{slateink}\colorlet{soft}{slateink}
\definecolor{rust}{HTML}{983D21}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Qizheng Duan},pdftitle={Sharp Bernstein constants for complex reciprocal polynomials},pdfsubject={Preprint, 3 January 2027},pdfkeywords={Bernstein inequality, reciprocal polynomials, critical values, spherical curves},colorlinks=true,urlcolor=tealink,citecolor=tealink,linkcolor=tealink,hypertexnames=false}
\newtheoremstyle{deep}{7pt}{7pt}{\itshape}{}{\color{navy}\normalfont\bfseries}{.}{.45em}{}
\theoremstyle{deep}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}

\newcommand{\K}{\kappa}

\newcommand{\ve}{\varepsilon}

\newcommand{\half}{\tfrac12}
\newcommand{\normi}[1]{\lVert #1\rVert_\infty}

\newcommand{\ev}{\mathrm e}

\newcommand{\ii}{\mathrm i}
\newcommand{\crit}{\operatorname{CV}}

\newcommand{\db}{\mathrm{dist}}

\newcommand{\step}[1]{\par\medskip\noindent\textsf{\bfseries\color{greenblue}#1}\quad}
\newcommand{\note}[1]{\par\smallskip{\color{muted}\sffamily\small #1\par}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\newcommand{\reviewhead}{%
\thispagestyle{titlepage}%
\noindent{\sffamily\small\bfseries\color{tealink}\MakeUppercase{Approximation theory}}\hfill
{\sffamily\small\color{slateink}Working paper}\par
\vspace{3pt}\noindent{\color{tealink}\rule{\linewidth}{0.72pt}}\par\vspace{6pt}
{\raggedright\color{darkink}\fontsize{20}{23.5}\selectfont\bfseries\noindent Sharp Bernstein constants for complex\\reciprocal polynomials\par}
\vspace{6pt}
\noindent{\sffamily\bfseries\color{darkink}Qizheng Duan}\hfill
{\sffamily\footnotesize \href{https://orcid.org/0009-0000-9292-3790}{ORCID 0009-0000-9292-3790}}\par
\vspace{1pt}
\noindent{\small School of Future Technology, University of Science and Technology of China\\
Hefei, Anhui 230026, China\enspace $\cdot$\enspace
\href{mailto:duanqizheng@mail.ustc.edu.cn}{\nolinkurl{duanqizheng@mail.ustc.edu.cn}}}\par
\vspace{7pt}\noindent{\color{lightrule}\rule{\linewidth}{0.5pt}}\par\vspace{3pt}
\begingroup\small
\noindent\textsf{\bfseries\color{tealink}Abstract.}\enspace
For complex polynomials of exact degree $n$ with palindromic
coefficients, let $\kappa_n$ be the largest ratio of the uniform norm of
the derivative to that of the polynomial on the unit circle.
We give a finite algebraic rule for $\kappa_n$ in every degree.
For $n\ge2$ the upper bound
$n/2-1+\sqrt{n^2/4+1}$ is attained exactly when $n\equiv2\pmod4$.
In all other degrees $n\ge3$, $\kappa_n^2$ is the largest critical
value of two explicit rational functions of three real variables.
The number of variables is independent of $n$.
The proof completes an extremal polynomial to a curve on the unit sphere.
A conserved signed projection recovers the rotation factors of this
curve from three initial data. We also obtain
$\kappa_n=n-1+n^{-1}+O(n^{-2})$.
\par\medskip\noindent\textsf{\bfseries\color{tealink}Keywords.}\enspace Bernstein inequality, reciprocal polynomials, critical values, spherical curves.\par
\smallskip\noindent\href{https://github.com/DamienHarry/rahman-constants/tree/v1.1.0}{\sffamily\footnotesize Verification materials\enspace $\cdot$\enspace rahman-constants \enspace v1.1.0}\par
\endgroup\medskip}
\renewcommand{\headrule}{\hbox to\headwidth{\color{lightrule}\leaders\hrule height .45pt\hfill}}
\fancypagestyle{titlepage}{\fancyhead{}\renewcommand{\headrule}{}}
\begin{document}
\reviewhead
\section{The sharp constant}\label{sec:constant}
The reciprocal symmetry of a complex polynomial is a relation among
its coefficients. It leaves their phases free. This distinction matters
for the derivative norm. On the unit circle the natural centering
$e^{-int/2}p(e^{it})$ is even, but need not be real. The two real
components of this centered curve will enter the proof on equal terms.

For $n\ge1$, consider the complex polynomials $p$ of \emph{exact}
degree $n$ satisfying $p(z)=z^np(1/z)$ for $z\ne0$. Equivalently,
$p_j=p_{n-j}$, with no conjugation. Following Rahman and Tariq
\cite[\S5, Question 1]{RT}, set
\[
   \K_n=\max_p\frac{\normi{p'}}{\normi{p}},\qquad
   \normi{p}=\max_{|z|=1}|p(z)|,\qquad
   h=\frac n2,\quad m=\lfloor h\rfloor,\quad d=h-1,\quad H=\sqrt{h^2+1}.
\]
\begin{thm}\label{thm:main}
The maximum is attained. For $n\ge2$,
\begin{equation}\label{eq:main}
 \boxed{\quad n-1<\K_n\le d+H,\qquad
  \K_n=d+H\quad\Longleftrightarrow\quad n\equiv 2\pmod4.\quad}
\end{equation}
For the remaining $n\ge3$ the exact answer is
\begin{equation}\label{eq:rule}
 \K_n=\sqrt{\max\big(\crit(F_+)\cup\crit(F_-)\big)} .
\end{equation}
Here $\crit(F)$ is the set of \emph{values} of $F$ at real critical
points in the open domain of Section~\ref{sec:recipe}. The union
in \eqref{eq:rule} is a nonempty finite set of real algebraic numbers.
The rational functions and their domains depend only on $n$.
\end{thm}

\noindent Finiteness in \eqref{eq:rule} refers to values. It does
not require the critical points to be isolated. The first six constants are
\[
\begin{array}{c|cccccc}
n&1&2&3&4&5&6\\ \hline
\K_n&\frac12&\sqrt{2}&
\sqrt{\frac{59+11\sqrt{33}}{24}}&
\frac{16}{3\sqrt3}&4.16589113442689\ldots&2+\sqrt{10}
\end{array}
\]
A separate rational certificate places $\K_5$ in an interval of length $10^{-23}$. Section~\ref{sec:small} gives direct low-degree proofs. For $n\ge2$ we also show that only finitely many monic extremizers occur.

\step{Size of the correction.}
The leading term beyond $n-1$ is $1/n$. More precisely, for $n\ge6$,
\[
 0< n-1+\frac1n-\K_n\le\frac{513}{n^2}.
\]
The coefficient 513 is conservative. A separate Lean proof establishes this estimate and $\lim_{n\to\infty} n(\K_n-n+1)=1$.

\section{An exact rule in three variables}\label{sec:recipe}
There are two charts, indexed by a sign $\sigma$. In either chart
the three parameters describe a time, a signed projection and a final
axis. The procedure first recovers the remaining axes by running the
rotation equations backwards. It then evaluates the objective in
the forward direction. The optimization in \eqref{eq:rule} is over
the resulting critical values, with all denominators kept nonzero.

Write $e=(0,0,1)$, $e_1=(1,0,0)$, $e_2=(0,1,0)$ and $Jv=e\times v$. Axes are horizontal unit vectors. Use right-handed rotations, so for an axis $a$ and $b=Ja$,
\[
 R_a(t)(u a+v b+w e)=u a+(v\cos t-w\sin t)b+(v\sin t+w\cos t)e .
\]
Fix $\sigma\in\{1,-1\}$. The variables are $(x,Q,\xi)\in\RR^3$ with $Q\ne0$. Use
\[
 \cos(t/2)=\frac{1-x^2}{1+x^2},\qquad
 \sin(t/2)=\frac{2x}{1+x^2},\qquad
 a_m=(A,B,0)=\sigma\frac{(1-\xi^2,\,2\xi,\,0)}{1+\xi^2}.
\]
Only these rational quantities and their double-angle expressions are required.

\step{1. Recover the axes.}
Set $\nu_m=(0,(QA+B)/h,1)$. For $j=m,m-1,\ldots,1$ form
\begin{equation}\label{eq:jump}
 \begin{split}
 \nu_{j-1}&=R_{a_j}(-t)\nu_j,\qquad Z=e\cdot\nu_{j-1},\\
 a_{j-1}&=\frac{(Q^2-Z^2)a_j+2QZ\,Ja_j}{Q^2+Z^2}.
 \end{split}
\end{equation}
This is a rotation in the horizontal plane. In even degree $a_0$ is unused.

\step{2. Compute a scalar.}
In odd degree take
\[
 v_0=\cos(t/2)\,Ja_0+\sin(t/2)e,\qquad w_0=\half a_0\times v_0.
\]
In even degree choose $v_0=u$ and $w_0=0$ with $u=e_1$ or $e_2$. For $j=1,\ldots,m$ form
\begin{equation}\label{eq:forward}
 v_j=R_{a_j}(t)v_{j-1},\qquad
 w_j=a_j\times v_j+R_{a_j}(t)w_{j-1},\qquad
 L=e_1\cdot(w_m+hJv_m).
\end{equation}
The formula for $w_j$ differentiates the rotation at \emph{fixed axes}. Define
\[
 F_\sigma(x,Q,\xi)=
 \begin{cases}
 L^2 & (n\ \text{odd}),\\
 L(e_1)^2+L(e_2)^2 &(n\ \text{even}).
 \end{cases}
\]

\step{3. Select the largest real critical value.}
Compute the three partial derivatives of $F_\sigma$, now including all dependence in \eqref{eq:jump}. Retain $Y=F_\sigma$ when all three vanish and the parameters are real with $Q\ne0$. Take the largest value in the pooled set and its positive square root as in \eqref{eq:rule}. Section~\ref{sec:finite} describes algebraic projection, including the test that prevents extraneous roots from entering.

\note{Lean guide \quad \code{Shoot/Core.lean}, \code{Shoot/Charts.lean}, \code{Exact/Selection.lean}.}

\section{Scope and proof strategy}\label{sec:history}
The problem asks for the norm in each prescribed degree
\cite{RT,Govil}. The bounds of Frappier, Rahman and Ruscheweyh
\cite{FRR,FRR2} give
\[
 n-1\ \le\ \K_n\ \le\ n-\half+\frac1{2(n+1)}\qquad(n\ge3).
\]
Results for polynomials whose zeros all lie in a prescribed half-plane include the 1976 paper of Govil, Jain and Labelle~\cite{GJL} and a recent paper of Dalal and Govil~\cite{DG}. No restriction on the zeros enters Theorem~\ref{thm:main}. The cases $1,2$ are classical. The cubic value appears in the December 2026 reports of Kravatskiy and Zhu~\cite{Krav,Zhu}.

The right side of \eqref{eq:main} equals $n-1+1/(H+h)$. Consequently $n-\K_n$ tends to $1$, and the envelope is sharp for infinitely many degrees. The supplementary phase analysis gives a more precise picture. With $\Delta=\db(d\pi/2,\pi\ZZ)$ it yields
\begin{equation}\label{eq:asymptotic}
 \K_n=d+H-\frac{\Delta^2}{2h^2}+O(h^{-3})
       =n-1+\frac1n+O(n^{-2}).
\end{equation}
The three possibilities for $\Delta$ are $0,\pi/4,\pi/2$. We include a proof of \eqref{eq:asymptotic} in Section~\ref{sec:phase}. \href{https://github.com/DamienHarry/rahman-constants/blob/v1.1.0/papers/supplementary-proofs.pdf}{Supplement~C} gives two further terms. Supplement~A analyzes the degree of the rational functions. The Lean development proves Theorem~\ref{thm:main} independently of these estimates.

\step{Why three variables suffice.}
Centering the polynomial makes its real and imaginary parts even trigonometric polynomials. At a maximizer, a count of contacts with the unit circle forces the missing squared modulus to be a single weighted square. It supplies a third coordinate and hence a curve on the sphere. Leading coefficients allow us to peel off one rotation at a time.

Each rotation contributes at most one unit to the velocity. The outermost one combines orthogonally with the phase $h$, explaining $H$ in \eqref{eq:main}. To determine the losses in the other degrees we pass a linear functional backwards through the product. The vertical components of its angular momenta vanish at all junctions. Two successive axes then have a common \emph{signed} projection. Equation~\eqref{eq:jump} reconstructs all the axes from this projection after normalization.

\step{What needs to be shown.}
It is enough that the two rational families contain one maximizer and every input supplies an admissible trial. This avoids deciding which zeros of a large stationary system are local maxima. It also makes it essential to handle the exceptional zero projection before passing to the rational functions.

\begin{center}
\includegraphics[width=.98\linewidth]{residues.pdf}\par
\smallskip
\begin{minipage}{.97\linewidth}\small
\textsf{\color{navy}\bfseries Scaled excess.} Values of $n(\K_n-n+1)$ by degree $n$. The dashed curve is $n/(H+h)$. Disks mark equality. Squares and diamonds use midpoints of the certified brackets in Section~\ref{sec:numerics}.
\end{minipage}
\end{center}

\section{A spherical completion at an extremum}\label{sec:lift}
Write $\ve=n-2m\in\{0,1\}$ and $X=\cos t$. Put
\[
\begin{array}{c|cccc}
\ve & w(t) & g(t)&W(X)=w(t)^2&G(X)=g(t)^2\\ \hline
0&1&\sin t&1&1-X^2\\
1&\cos(t/2)&\sin(t/2)&(1+X)/2&(1-X)/2 .
\end{array}
\]
We first allow zero outer coefficients, keeping the same symmetry index $n$. On the unit circle the centered polynomial becomes
\begin{equation}\label{eq:center}
 f(t)=\ev^{-\ii ht}p(\ev^{\ii t})=w(t)q(X),\qquad
 q=A+\ii B,\qquad A,B\in\RR[X],\quad \deg A,\deg B\le m .
\end{equation}
Indeed the symmetric pairs give $\cos((j+\ve/2)t)$, $0\le j\le m$. After division by $w$ as a trigonometric identity the three-term recurrence gives polynomials of respective degrees $j$. This triangular change of basis is invertible. In particular $\deg q=m$ gives exact degree $n$.

The unit ball and the objective at time $t$ are respectively
\begin{equation}\label{eq:real}
 W(X)|q(X)|^2\le1\quad(-1\le X\le1),\qquad
 |p'(\ev^{\ii t})|=|\dot f(t)+\ii h f(t)|.
\end{equation}
The coefficient body is compact by interpolation at $m+1$ points with $W>0$. The closed ball has a joint maximum over $q$ and one period. We first fix a time with $\sin t\ne0$ and maximize over $q$ only.

\begin{lem}\label{lem:contacts}
Every such maximizer has at least $m+1$ distinct contacts $X\in[-1,1]$ at which $W|q|^2=1$.
\end{lem}
\begin{proof}
Let $\mathcal Lq=\dot f+\ii h f$ at this time. Suppose the contact set has at most $m$ points. Let $D$ be the monic polynomial with these simple zeros and no others. We have $\mathcal LD\ne0$. If $D(X)\ne0$ the imaginary part is nonzero, while at a zero the term $-w\sin t\,D'(X)$ is nonzero.

Choose a complex multiple $R$ of $D$ with $|\mathcal LR|>|\mathcal Lq|$ and aligned phase if $\mathcal Lq\ne0$. In a neighborhood of the contact set we have $\sqrt W|R|<1$. There $(1-u)q+uR$ is admissible for $0\le u\le1$ by convexity. On the compact complement $q$ has uniform slack, so the same holds for small $u>0$. This strictly improves the objective.
\end{proof}

\begin{lem}\label{lem:lift}
There is a real polynomial $C$ such that, identically in $X$,
\begin{equation}\label{eq:lift}
 W(A^2+B^2)+G C^2=1,\qquad \deg C\le m-1+\ve .
\end{equation}
A bound of $-1$ requires the zero polynomial.
\end{lem}
\begin{proof}
Take $C=0$ if the defect vanishes identically. Otherwise $1-W(A^2+B^2)$ has degree at most $2m+\ve$ and is nonnegative on the interval. Every interior contact is a double zero at least. In even degree the $m+1$ contacts force both endpoints, with the remaining $m-1$ internal. In odd degree $-1$ cannot be a contact, and $1$ together with $m$ interior contacts is forced. In either case the count exhausts the degree. The quotient by $G$ is a positive multiple of a square, giving \eqref{eq:lift}.
\end{proof}

\section{Peeling rotations}\label{sec:peel}
Consider the spherical curve $v(t)=(wA,wB,gC)$ from \eqref{eq:lift}, with polynomials evaluated at $X=\cos t$. For an axis $a$ let $b=Ja$, and express its two planar polynomials in the frame $(a,b)$ as $(U,Y)$. Under $R_a(-t)$ the first one stays $U$ and the other two change by
\begin{equation}\label{eq:inverse}
\begin{array}{c|cc}
\ve & Y_{\rm new} & C_{\rm new} \\ \hline
0 & XY+(1-X^2)C & XC-Y\\
1 & XY+(1-X)C   & XC-(1+X)Y.
\end{array}
\end{equation}
These are identities at the zeros of $w$ and $g$ as well. The new triple satisfies the same norm identity because rotations preserve length and the interval is infinite.

\begin{lem}\label{lem:reduction}
Every triple in \eqref{eq:lift} is obtained by at most $m$ planar-axis rotations through $t$ from a base of the following kind. In even degree the base is any horizontal unit vector. In odd degree it is
\[
              \pm\bigl(\cos(t/2)\,Ja_0+\sin(t/2)e\bigr)
\]
for some planar axis $a_0$. Conversely, every such product gives a triple of the indicated degrees with norm identity \eqref{eq:lift}.
\end{lem}
\begin{proof}
The assertion at $m=0$ follows by comparing constant and linear coefficients. For $m>0$ write $r=C_{m-1+\ve}$, with subscripts denoting coefficients. The highest coefficient in \eqref{eq:lift} gives $A_m^2+B_m^2=r^2$. If $r=0$ we can lower $m$ immediately. Otherwise choose $b$ so that $(A_m,B_m)=r b$ in the plane, whence $U_m=0,\ Y_m=r$.

The next coefficient gives
\[
Y_{m-1}=\begin{cases}
 C_{m-2}&(\ve=0),\\
 C_{m-1}-r &(\ve=1),
\end{cases}
\]
where $C_{-1}=0$. In \eqref{eq:inverse} these two leading comparisons lower the degree bounds by one. For example in the even case $C_{\rm new}$ has degree at most $m-2$ and $Y_{\rm new}=C-XC_{\rm new}$. In the odd case the leading two coefficients of $C_{\rm new}$ vanish and the leading coefficients of $Y_{\rm new}$ through degree $m$ vanish. Induction proves the first assertion. For the converse, change the signs of the off-diagonal terms of \eqref{eq:inverse}. This raises the permissible degrees by one and preserves the identity.
\end{proof}

\step{Equality of the two optimization problems.}
Let $v$ be the endpoint of a chain of length at most $m$ and $w_*=\dot v$. The norm of the horizontal projection of $w_*+hJv$ is the objective in \eqref{eq:real}. All chains define feasible $q$. Conversely at each regular time Lemmas~\ref{lem:contacts}--\ref{lem:reduction} give a chain attaining the fixed-time maximum. Continuity in $t$ for each $q$ extends the bound to $\sin t=0$. The chain maximum exists since the number of possible lengths is finite, the axes and base directions are compact, and all expressions are $4\pi$-periodic. Denote this common maximum by $K$. We will show that a chain attaining it synthesizes a polynomial of exact degree $n$.

\section{The envelope and a strict lower estimate}\label{sec:upper}
For the linearized objective take a horizontal unit vector $\lambda$ and put
\[
 L=\lambda\cdot(w_m+hJv_m).
\]
Here and below, the index $m$ refers to a full chain unless its length is specified separately. Taking the maximum over $\lambda$ recovers the projected norm. Simultaneous rotation about $e$ makes $\lambda=e_1$ available without loss. A global sign on the initial odd state can be absorbed in $\lambda$.

The velocity of a chain with $k$ full rotations is at most $k+\ve/2$, by \eqref{eq:forward}. If the last axis is $a$, its contribution and the phase term combine into $(a+he)\times v_m$, whose length is at most $H$. Thus for $n\ge2$ a full chain gives $L\le d+H$. A shorter chain gives $L\le h+d$ directly. This already proves the upper estimate for the enlarged ball.

\step{An orbit meeting the envelope.}
Let the last axis be $a=e_1$. Let $b=Je_1$, take
\[
 T=(a+h b)/H,\qquad v(t)=R_a(t)R_T(dt)JT .
\]
For odd $n$ the rotation of length $d$ includes the initial half rotation. If $d$ is an even integer, at $t=\pi/2$ the inner vector is $\pm JT$. Immediately before the last rotation its velocity is $\pm d e$. Projecting on $\lambda=\mp b$ gives $H+d$. Indeed, for the positive sign the terminal vector is $(-h a+e)/H$ and $R_a(\pi/2)e=-b$. This covers $n\equiv2\pmod4$, including $n=2$.

\step{Strictness in all degrees.}
In the same construction replace $T$ by $b$. With $s=\sin t,\ c=\cos t,\ C=\cos(dt),\ S=\sin(dt)$ its centered planar function is $-C-\ii s S$. The squared objective becomes
\begin{equation}\label{eq:strict}
 (h+ds)^2+2(h+ds)cCS-2dc^2S^2 .
\end{equation}
At $\pi/2$ this is $(2h-1)^2$. In odd degree its first derivative there equals $-(2h-1)\sin(d\pi)\ne0$. If $4\mid n$, then $d$ is an odd integer. At $\pi/2+\delta$ the coefficient of $\delta^2$ in \eqref{eq:strict} is $d(2h-3)>0$. The envelope construction settles the other degrees. In all cases
\begin{equation}\label{eq:strict2}
                        K>2h-1=h+d .
\end{equation}

\step{Why full degree is attained.}
A maximizing chain must have length $m$. If its two horizontal polynomials $A,B$ both lost a degree, \eqref{eq:lift} would force the corresponding degree drop in $C$. Lemma~\ref{lem:reduction} would give the same centered curve with a shorter chain, contradicting \eqref{eq:strict2}. Thus $\deg q=m$. The polynomial given by \eqref{eq:center} has degree exactly $n$ and norm one, since any norm strictly below one would allow rescaling. We have proved $K=\K_n$ with attainment.

\step{No cancellation.}
Two adjacent opposite axes cancel. This includes the junction between an odd initial half rotation and the first full rotation, since their product then leaves a half rotation with the reversed sign of the vertical term. In even degree the innermost axis cannot be parallel to the initial horizontal vector. Each of these obstructions would shorten the chain. Also, $\sin t\ne0$ at an optimum. When $\sin t=0$ the centered horizontal derivative vanishes for integral frequencies or when $\sin(t/2)=0$. In the remaining odd case the horizontal position vanishes. The objective in either case is at most $h$.

\section{Directions of equality}\label{sec:rigid}
Set $R_j=R_{a_j}(t)$. Choose the maximizing $\lambda$ and transport it backwards,
\[
 u_m=\lambda,\qquad u_{j-1}=R_j^{-1}u_j,\qquad
 N_j=v_j\times u_j,\qquad Z_j=e\cdot N_j .
\]
The symbol $N_j$ here denotes a vector. One has $N_j=R_jN_{j-1}$, so $r=|N_j|\le1$ is constant. Expanding the velocity in \eqref{eq:forward} gives the identity
\begin{equation}\label{eq:expansion}
 L=hZ_m+\sum_j^* a_j\cdot N_j ,
 \qquad
 \sum_j^* b_j=\sum_{j=1}^m b_j+\begin{cases} b_0/2 & (\ve=1),\\ 0 &(\ve=0).\end{cases}
\end{equation}
The half term follows from $w_0=\half a_0\times v_0$ in odd degree. For an optimum \eqref{eq:strict2} implies $Z_m>0$ and $L-hZ_m>0$, since the sum is at most $h$ and $Z_m\le1$.

\begin{prop}\label{prop:cap}
If $K=d+H$ then $n\equiv2\pmod4$.
\end{prop}
\begin{proof}
The case $d=0$ is immediate. For $d>0$, write $a=a_m$. Equality in
\[
 L=(a+he)\cdot N_m+\sum_{j<m}^*a_j\cdot N_j\ \le\ (H+d)r\ \le\ H+d
\]
forces $r=1$, $N_m=(a+he)/H$, and $N_j=a_j$ at every earlier step. In particular $N_{m-1}=R_a(-t)N_m$ is horizontal, so $\cos t=0$. Since $\lambda$ is horizontal and perpendicular to $N_m$, it is $\pm Ja$. Hence $u_{m-1}=\pm e$. From $r=1$ we conclude that $v_{m-1}$ is horizontal.

All earlier axes are the same horizontal direction $T$. In fact each $R_j$ fixes its own axis and $N_j=a_j$ there. In even degree $v_0=\pm JT$ because $v_0\perp N_0$, and in odd degree the initial half orbit is prescribed. Thus $v_{m-1}=\pm R_T(dt)JT$ and $\sin(dt)=0$. With $t$ an odd multiple of $\pi/2$ and $2d$ an integer this requires $4\mid 2d$. Equivalently $n\equiv2\pmod4$.
\end{proof}

\noindent This completes \eqref{eq:main}. For the remainder of the proof assume $n\ge3$ and $n\not\equiv2\pmod4$.
\note{Lean guide \quad Rigidity is in \code{Flow/Rigidity.lean}. Exact degree is in \code{Sharp/Equivalence.lean}.}

\section{A signed first integral}\label{sec:integral}
Write $s=\sin t$, $c=\cos t$ and $k=c/s$. All three quantities are evaluated at a maximizing chain, so $s\ne0$. In addition to $u_j$ transport a vector $y_j$ by
\begin{equation}\label{eq:costate}
 y_m=h(\lambda\times e),\qquad
 y_{j-1}=R_j^{-1}(y_j+u_j\times a_j).
\end{equation}
For fixed outer axes, $L=y_j\cdot v_j+u_j\cdot w_j$. Define
\[
 M_j=v_j\times y_j+w_j\times u_j,\qquad
 P_j=(M_j)_\parallel+k(N_j)_\parallel ,
\]
where $\parallel$ denotes horizontal projection. Direct substitution gives
\begin{equation}\label{eq:moment}
 N_j=R_jN_{j-1},\qquad M_j=R_jM_{j-1}+a_j\times N_j .
\end{equation}
In particular $N_j\cdot M_j$ is constant.

\begin{lem}\label{lem:edge}
At an optimum $e\cdot M_j=0$ for every $0\le j\le m$. With $b_j=Ja_j$, for $1\le j\le m$,
\begin{equation}\label{eq:edge}
 b_j\cdot P_j=-Z_j,\qquad
 b_j\cdot P_{j-1}=Z_{j-1},\qquad
 a_j\cdot P_j=a_j\cdot P_{j-1}.
\end{equation}
For $\ve=1$ one has also $b_0\cdot P_0=-Z_0$.
\end{lem}
\begin{proof}
Rotate the entire initial part of the product, up to and including stage $j$, about $e$, leaving the later axes fixed. By equivariance this rotates both $v_j$ and $w_j$. The derivative of $L$ is $e\cdot M_j$, hence zero. Taking vertical components of \eqref{eq:moment} and its inverse gives
\[
  0=s\, b_j\cdot M_{j-1}+c\, b_j\cdot N_{j-1}-sZ_{j-1},
 \qquad
  0=-s(b_j\cdot M_j+Z_j)-c\, b_j\cdot N_j.
\]
The axial components are unchanged. This proves \eqref{eq:edge}.

For the half step write $\gamma=t/2$ and $v_0=\delta(\cos\gamma\,b_0+\sin\gamma\,e)$, $\delta=\pm1$. Then $N_0\cdot v_0=0$, and
\[
 b_0\cdot N_0=-\tan\gamma\,Z_0,\qquad
 M_0\cdot v_0=\half u_0\cdot a_0=-\frac{\delta Z_0}{2\cos\gamma}.
\]
Thus $b_0\cdot M_0=-Z_0/(2\cos^2\gamma)$. Adding $k b_0\cdot N_0$ gives $-Z_0$, as asserted.
\end{proof}

\begin{lem}\label{lem:time}
One scalar $q_*$ satisfies, for every full step,
\begin{equation}\label{eq:signed}
      P_j=q_* a_j-Z_j b_j,\qquad
      P_{j-1}=q_* a_j+Z_{j-1} b_j .
\end{equation}
The first relation also holds for the initial half step. Moreover
\begin{equation}\label{eq:time}
                 h q_* = k (L-hZ_m) .
\end{equation}
\end{lem}
\begin{proof}
At a shared state the projections of $P_j$ onto $b_j$ and $b_{j+1}$ are opposite. Thus its two axial projections have the same square. If their signs are opposite and $P_j\ne0$, the full coordinate pairs in the two oriented bases are negatives. This forces $a_{j+1}=-a_j$, which is excluded. If $P_j=0$ the axial projections coincide trivially. Combining with \eqref{eq:edge} proves \eqref{eq:signed}.

For the time derivative let the rotation angles vary independently, keeping the coefficients of $a_j\times v_j$ in the velocity updates fixed. Changing the angle of a single step rotates its output pair $(v_j,w_j)$ rigidly around $a_j$. This follows by differentiating the two terms of \eqref{eq:forward}. Consequently the partial derivative of $L$ with respect to this angle is $a_j\cdot M_j$. Returning to common time, stationarity and \eqref{eq:expansion} give
\[
 0=\sum_j^* a_j\cdot M_j=h q_* - k\sum_j^* a_j\cdot N_j
   =h q_* - k(L-h Z_m).
\]
This includes the half weight at $j=0$ in odd degree.
\end{proof}

\section{Excluding the singular branch}\label{sec:singular}
\begin{prop}\label{prop:singular}
If $q_*=0$ at an optimum, the envelope $d+H$ is attained.
\end{prop}
\begin{proof}
By \eqref{eq:time} and $L>h$ we have $c=0$, so $P_j=M_j$. At every junction the common vector would give opposite axes if nonzero, by \eqref{eq:signed}. Hence $P_j=0$ and $Z_j=0$ for $1\le j<m$, also for $j=0$ in odd degree. In even degree $M_0$ is horizontal and perpendicular to $v_0$ since $w_0=0$. As $P_0=Z_0 b_1$, a nonzero $P_0$ would force $v_0$ parallel to $a_1$, again impossible. Thus $P_0=0=Z_0$ in either parity.

At the endpoint abbreviate $v=v_m$, $w_*=w_m$ and $Z=Z_m$. Since $v\cdot w_*=0$, a scalar-product identity gives
\begin{equation}\label{eq:invariant}
  N_m\cdot M_m=-(v\cdot\lambda)L .
\end{equation}
The left side vanishes because $M_0=0$ and \eqref{eq:moment} preserves this inner product. Thus $v\perp\lambda$ and $r=1$. All full rotations preceding the outermost one carry a horizontal unit normal to a horizontal unit normal through an odd quarter turn. Hence their axes are parallel to these normals. For the odd half step this follows from $b_0\cdot N_0=-\tan(t/2)Z_0=0$.

Each of these earlier axial contributions is therefore $1$ or $-1$ before weighting. A single negative contribution would cost at least one unit even for the half step, giving $L\le d+H-1<h+d$. All signs are positive, so the earlier contributions sum to $d$.

Finally take $\lambda=e_1$, $a_m=(A,B,0)$ and $v_z=e\cdot v$. We have $N_m=Z e+v_z e_2$. The first component of $P_m=M_m=-ZJa_m$ gives $h v_z=BZ$. Since $Z_{m-1}=0$ and $c=0$ we also have $A v_z=0$. But
\[
                     Bv_z+hZ=L-d>h .
\]
Thus $v_z\ne0$, $A=0$ and $B=\pm1$. Using $Z>0$, $Z^2+v_z^2=1$ we get $Z=h/H$ and $v_z=B/H$. The displayed left side equals $H$, completing the proof.
\end{proof}

\noindent Propositions~\ref{prop:cap} and~\ref{prop:singular} imply $q_*\ne0$ in every remaining degree. This is the step that guarantees regularity of the rational recurrence at the global maximum.

\section{Reconstructing a maximizer}\label{sec:recovery}
Normalize $N_j,P_j,Z_j,q_*$ simultaneously by the positive number $Z_m$. Write $\nu_j=N_j/Z_m$ and $Q=q_*/Z_m$. With $\lambda=e_1$ write $a_m=(A,B,0)$. The terminal identities are
\[
 N_m=Z_m e+(e\cdot v_m)e_2,\qquad
 e_1\cdot P_m=h(e\cdot v_m)=q_* A+Z_m B .
\]
Consequently $\nu_m=e+((QA+B)/h)e_2$, exactly the prescribed start of \eqref{eq:jump}.

Apply the inverse rotation to get $\nu_{j-1}$ and set $Z=e\cdot\nu_{j-1}$. On identifying the horizontal plane with $\CC$, equation~\eqref{eq:signed} reads at a junction
\[
 (Q+\ii Z)a_j=(Q-\ii Z)a_{j-1}.
\]
This is precisely the second line of \eqref{eq:jump}. It recovers the ordered list of full axes and in odd degree the initial half axis. Since $\sin t\ne0$ we can use $x=\sin(t/2)/(1+\cos(t/2))$ to recover the two half-angle coordinates. The two direction charts cover every $a_m$.

In odd degree the square in $F_\sigma$ removes the possible global sign. In even degree $L(u)$ is linear in the initial unit vector $u$. Hence $L(e_1)^2+L(e_2)^2$ is the maximum of $L(u)^2$, attained by taking $u$ in the direction of the two coefficients when they are nonzero. Every chart point produces a genuine unit-axis chain, so its trial value is at most $K^2$. At the recovered parameters the value is at least $K^2$. Thus it equals $K^2$, at an interior point of the domain. All three partial derivatives vanish there.

\section{Finiteness and exact evaluation}\label{sec:finite}
\begin{lem}\label{lem:finite}
For a rational function in finitely many real variables with rational coefficients, the critical values on the open set where the displayed divisions are valid are contained in the zeros of a single nonzero polynomial over $\mathbb Q$.
\end{lem}
\begin{proof}
We give the argument implemented in Lean. Over any characteristic-zero field $E$, an element $y$ transcendental over $\mathbb Q$ admits a $\mathbb Q$-derivation $D$ of $E$ with $D y=1$. Indeed extend $y$ to a transcendence basis and differentiate with respect to $y$ in the rational function field of that basis. The derivation extends uniquely across a separable algebraic extension. For a simple extension the derivative of the defining minimal-polynomial identity uniquely determines the derivative of the generator, since the formal derivative at the generator is nonzero. This construction on finite subextensions agrees on overlaps.

Enumerate the nonzero rational polynomials in one variable. If no single polynomial worked, the product of the first $k$ would fail for each $k$. Choose a critical point for which the value avoids those first $k$ zero sets. Pass to a nonprincipal ultrapower of $\RR$ along this sequence. The image $y$ of the values is transcendental, whereas the three formal partials (or all partials in the general statement) vanish. The chain rule gives $D y=\sum_i (\partial_i F)D x_i=0$ for every $\mathbb Q$-derivation, a contradiction.
\end{proof}

\step{Eliminate the parameters.}
For each chart write $F_\sigma=U/V$ with polynomials over $\mathbb Q$ and $V$ nonzero throughout $Q\ne0$. One may simply propagate numerator and denominator pairs through the recurrence. Set
\[
 D_i=V\partial_i U-U\partial_i V,\qquad i=x,Q,\xi .
\]
The following formula has one free real variable $Y$.
\begin{equation}\label{eq:project}
 \exists x,Q,\xi\in\RR\qquad
 QV\ne0,\quad D_x=D_Q=D_\xi=0,\quad U-YV=0 .
\end{equation}
Real quantifier elimination~\cite{BPR} followed by real-root isolation gives the finite set selected by this formula. Pool the two answers. By Lemma~\ref{lem:finite} and Section~\ref{sec:recovery}, the largest retained value exists and equals $K^2$. This finishes the proof of Theorem~\ref{thm:main}.

An alternative is to compute an eliminant after adjoining $TQV=1$, then test every candidate root by \eqref{eq:project}. Taking the largest real zero of an arbitrary annihilator alone would be unsafe. Parameters must be real, divisions must be defined, and a positive-dimensional set of critical points may give a single critical value.

\step{Recover a polynomial.}
For a winning root choose a real triple satisfying \eqref{eq:project}. Reconstruct the axes and the base vector as above. With these fixed, use \eqref{eq:forward} at a variable angle and take the horizontal coordinates $f=v_x+\ii v_y$. Then $p(\ev^{\ii t})=\ev^{\ii ht}f(t)$, or equivalently obtain its coefficients by the Laurent expansion in $\ev^{\ii t/2}$. In the even case $L(e_1),L(e_2)$ in the base prescription are computed at the winning time. The resulting polynomial attains the bound and therefore has exact degree $n$. Sections~\ref{sec:peel}--\ref{sec:upper} justify this last conclusion even though trial inputs can have lower degree.

\step{Every extremizer.}
In the regular branch the preceding reconstruction recovers all extremizing polynomials up to scalar multiplication. In fact normalize any extremizer and take a time of maximum derivative. The time is regular by Section~\ref{sec:upper}, so the polynomial itself admits the lift and decomposition. Rotating the output phase rigidly makes $\lambda=e_1$. Sections~\ref{sec:integral}--\ref{sec:recovery} recover its axes. In odd degree the remaining sign is immaterial. In even degree, equality in the two-dimensional linear optimization fixes the base up to sign. Thus retaining \emph{all} triples at the greatest value, followed by the stated reconstruction, is sufficient.

When $n\equiv2\pmod4$, the chain $R_{e_1}(t)R_T(dt)JT$ of Section~\ref{sec:upper} gives every extremizer up to scalar multiplication and conjugation of coefficients. To see this, put the last axis along $e_1$ by a phase rotation. For $d>0$ the proof of Proposition~\ref{prop:cap} forces $\cos t=0$. By conjugation we may take $t=\pi/2$, whence
\[
 N_{m-1}=R_{e_1}(-\pi/2)(e_1+he)/H=T.
\]
All previous axes equal $T$ and the base is $\pm JT$. When $d=0$ equality still forces $N_m=(e_1+he)/H$, $\lambda=\pm e_2$ and $v_m=\lambda\times N_m$. Rotating $v_m$ backwards must give a horizontal base. Its vertical component is $\mp\cos t/H$, up to the choice of sign. Again $t=\pi/2$ can be used, and the base is $\pm JT$.

\step{Uniqueness at a fixed point.}
At a fixed regular time, normalize two optimizers by making $\mathcal Lq$ positive real. Their midpoint is still optimal, so by Lemma~\ref{lem:contacts} it has $m+1$ contacts. Strict convexity of the complex unit disk forces agreement at all these nodes. Polynomial interpolation gives equality. Section~\ref{sec:numerics} shows that only finitely many observation points can realize the global maximum when $n\ge2$.

\step{Size of the computation.}
Equations~\eqref{eq:jump}--\eqref{eq:forward} take $O(n)$ arithmetic operations at a given triple. \href{https://github.com/DamienHarry/rahman-constants/blob/v1.1.0/papers/supplementary-proofs.pdf}{Supplement~A} bounds the total degree of reduced $U,V$ by $2000m^2$ and their coefficient bit sizes by $O(n^2\log(n+1))$. It gives an exact algorithm polynomial in the \emph{value} of $n$ using fixed-dimensional real elimination. These estimates concern a mathematical algorithm. Expanding high-degree expressions and real elimination can still be expensive.

\note{Formal scope \quad \code{Statement.three_variables} checks the finite real selection by rational expressions and their three formal partials. The elimination implementation and its complexity are separate from the Lean result.}

\section{Direct solutions in small degrees}\label{sec:small}
The general selection works in degrees three and four. An interpolation proof gives simpler answers and also identifies the extremizers. Throughout this section set $r=\sqrt{33}$ and assume $\normi{p}\le1$. On $-\pi<t<0$ the variable $X=\cos t$ increases. The derivative after removing the unit phase can be written $\sum_j\lambda_j V_j$ in terms of weighted nodal values with $|V_j|\le1$. On the other half the coefficients become $-\overline{\lambda_j}$. Thus both halves, including endpoints by continuity, are covered by
\begin{equation}\label{eq:cauchy}
 \left|\sum_j\lambda_j V_j\right|^2\le
 \left(\sum_j\frac{|\lambda_j|^2}{w_j}\right)
 \left(\sum_j w_j |V_j|^2\right)\le\sum_j\frac{|\lambda_j|^2}{w_j}
\end{equation}
for positive weights summing to one.

\step{Degree three.}
Write $y=(1+X)/2$ and $p(\ev^{\ii t})=\ev^{3\ii t/2}\sqrt y\,L(y)$ with $L$ affine. On the increasing half the derivative functional is
\[
 D_yL=\half\left[\sqrt{1-y}\,(L(y)+2yL'(y))+3\ii\sqrt y\,L(y)\right].
\]
Put
\[
 a=\frac{r-3}{8},\qquad y_*=\frac{r+3}{12}=\frac1{4a},\qquad
 w=\frac{77+3r}{176}.
\]
Interpolation at $a,1$ gives $D_yL=\lambda_a\sqrt a\,L(a)+\lambda_1 L(1)$ with
\[
 |\lambda_a|^2=\frac{(1-y)(1+3y)}{4a(1-a)^2},\qquad
 |\lambda_1|^2=\frac{(9-12a)y^2+(8a^2-6a)y+a^2}{4(1-a)^2}.
\]
The weighted sum is a quadratic with the required maximum,
\[
 \frac{|\lambda_a|^2}{w}+\frac{|\lambda_1|^2}{1-w}
   =\frac{59+11r}{24}-\frac{1+r}{2}(y-y_*)^2.
\]
For $\delta=\sqrt{4a-1}$ set $L_*(y)=(2y-2a-1-\ii\delta)/(2a)$. One checks
\[
 1-y|L_*(y)|^2=\frac{(1-y)(y-a)^2}{a^2},\qquad
 D_{y_*}L_*=\frac{(21+5r)\delta+\ii(r-15)}{24\sqrt a}.
\]
The right-hand squared modulus is $(59+11r)/24$. This confirms the known cubic value. The next degree needs a moving interpolation node.

\step{Degree four.}
Here $p(z)=z^2Q((z+z^{-1})/2)$ with $\deg Q\le2$. Take $s=\sqrt{1-X^2}$ and $D_XQ=sQ'(X)+2\ii Q(X)$. Interpolate at $-1,a,1$ with $a=3X/11$, holding the nodes fixed when applying $D_X$. The three coefficients are
\[
 \lambda_\pm=\frac{s(2X-a\pm1)+2\ii(X-a)(X\pm1)}{2(1\mp a)},\qquad
 \lambda_a=\frac{-2sX+2\ii(1-X^2)}{1-a^2}.
\]
Use
\[
 w_\pm=\frac{20\pm39X+27X^2}{128},\qquad
 w_a=\frac{44-27X^2}{64}.
\]
They sum to one and are positive since $39^2<4\cdot20\cdot27$. With $u=X^2$ set
\[
 \begin{split}
 B(u)&=(121-9u)^2(400-441u+729u^2)(44-27u),\\
 J_0(u)&=416240+39204u+431811u^2-34263u^3 .
 \end{split}
\]
Expansion, using $s^2=1-u$, gives the gap identity
\begin{equation}\label{eq:qgap}
 \frac{256}{27}-\sum_{j\in\{-,+,a\}}\frac{|\lambda_j|^2}{w_j}
 =\frac{64(27u-11)^2J_0(u)}{27 B(u)}.
\end{equation}
The middle factor of $B$ is $128^2w_+w_->0$. Also $431811-34263u>0$, so $J_0$ is positive. This proves the upper bound. For equality take
\[
 Q_*(X)=\frac{r(3X^2-2)-3X-\ii\sqrt3(1+rX)}{12},
 \qquad X_*=\frac r9 .
\]
Then
\[
 1-|Q_*(X)|^2=\frac{(1-X^2)(rX-1)^2}{16},\qquad
 D_{X_*}Q_*=\frac{40\sqrt3-8\ii r}{27}.
\]
These prove feasibility and equality. In particular $\K_4=16/(3\sqrt3)$.

\step{A check of the three-variable rule.}
For $n=4$ the positive chart has a critical point with
\[
 t=-\arccos(r/9),\qquad x=\tan(t/4),\qquad
 Q=-\frac{\sqrt{11}}5,\qquad \xi=\frac{\sqrt{11}-6}5.
\]
Substitution gives $F_+=256/27$. The preceding bound already implies stationarity at this interior point. An independent calculation of the three partials in $\mathbb Q(\sqrt3,\sqrt{11})$ uses the local coordinate $\tan(t/2)$ in place of $x$. The change has nonzero derivative here.

\step{All equality cases in these degrees.}
The two gap identities force $y=y_*$ or $X=\pm X_*$, respectively. Conjugating the coefficients and, for degree four, replacing $z$ by $-z$ move the maximizing point to our designated half-circle and node. At that point equality in \eqref{eq:cauchy} forces the nodal vector to be proportional to $(\overline{\lambda_j}/w_j)_j$. Interpolation determines the polynomial up to a nonzero scalar. The given symmetries and scalar multiples therefore exhaust the two classes of examples in degrees three and four.

\note{The Lean code verifies the two values and attainment. The last classification argument is a mathematical addendum.}

\section{A phase correction to the envelope}\label{sec:phase}
This section is independent of the stationary equations. We prove \eqref{eq:asymptotic} directly by matching a trial construction to a quantitative loss estimate. Write $\epsilon=1/h$. All estimates are as $n\to\infty$ and are uniform through the four residue classes.

\subsection*{A trial with an adjusted inner direction}
Choose $t_0$ nearest to $\pi/2$ with $dt_0\in\pi\ZZ$. For large $n$ it lies in $(0,\pi)$. Put $u=\cos t_0$, $v=\sin t_0$, $(\alpha,\gamma)=(h,1)/H$ and $E=\cos(dt_0)=\pm1$. Hold these numbers fixed. For a variable $t$ set $X=\cos t,\ s=\sin t,\ B=\cos((d-1)t)$ and
\[
 R=-u B,\qquad
 Y=\cos(dt)+(v-1)XB,\qquad Z=\sin(dt)+(v-1)s B .
\]
Since $Y+\ii Z=\ev^{\ii t}(v B+\ii\sin((d-1)t))$, we have $R^2+Y^2+Z^2=1$. Take the centered trial function
\[
 f=\alpha Y-\gamma R+\ii\{s Z-X(\alpha R+\gamma Y)\}.
\]
It has the required cosine frequencies, integral or half-integral, of size at most $h$. Moreover
\[
 1-|f|^2=\big[X Z+s(\alpha R+\gamma Y)\big]^2 .
\]
It is therefore a feasible trial in the enlarged ball, whose maximum equals $\K_n$.

At $t_0$, $B=uE$ and $\dot B=(d-1)v E$. Substitution gives
\begin{align*}
 \K_n&\ge E(h\Re f+\Im\dot f)(t_0)\\
 &=h\alpha+(d+\gamma)v+u^2[h\gamma+\alpha(d-2)v]\\
 &\quad +(v-1)\big\{h\alpha u^2+v(2u^2+(d-1)v^2)+\gamma v(3-d)u^2\big\}.
\end{align*}
Now $u^2=\Delta^2/d^2+O(d^{-4})$, $v=1-u^2/2+O(u^4)$, $\alpha=1+O(\epsilon^2)$ and $h\gamma=1+O(\epsilon^2)$. After the constant term $d+H$, the coefficient of $u^2$ up to $O(\epsilon)$ equals
\[
 -d/2+(d-1)-(d-1)/2=-1/2 .
\]
The discarded terms are $O(\epsilon u^2+h u^4)=O(\epsilon^3)$. Thus the optimum gap $D=d+H-\K_n$ satisfies $D\le\Delta^2\epsilon^2/2+O(\epsilon^3)$.

\subsection*{A necessary phase constraint}
We may take $0\le t\le\pi$ at the optimum. The squared objective is periodic, and a reflection $C$ in a vertical plane changes $t$ to $-t$ on changing the axes to $Ca_j$, the initial horizontal state to its reflection, and $\lambda$ to $-C\lambda$. This uses $R_{Ca}(-t)C=CR_a(t)$ and $JC=-CJ$. For an initial half step, reflect the horizontal input, which amounts to reversing the sign in Lemma~\ref{lem:reduction} when replacing $a_0$ by $Ca_0$.

Write $\eta_j=N_j/r$, $z_j=e\cdot\eta_j$, $a=a_m$, $b=Ja$ and $\eta_*=(a+he)/H$. With $\beta_j=1$ for a full step and $\beta_0=1/2$ if present, \eqref{eq:expansion} gives
\begin{equation}\label{eq:loss}
 D=(1-r)(d+H)+\tfrac{rH}{2}|\eta_m-\eta_*|^2+
     r\sum_{j<m}\beta_j E_j,\qquad E_j=\half|a_j-\eta_j|^2 .
\end{equation}
The sum includes only actual steps. Both the input and output heights of each earlier step have square at most $2E_j$ since its own axis is fixed.

For a unit normal $\eta$ of height $z$ set $R=\sqrt{1-z^2}$ and use the orthonormal frame
\[
 l=(\eta\times e)/R,\qquad p=(e-z\eta)/R
\]
in $\eta^\perp$. It is defined on all stages up to the penultimate output since $\sum_{j<m} E_j=O(\epsilon^2)$. Write the state as $l\cos\phi-p\sin\phi$. On one step with angle $\tau=\beta_j t$ the phase increment $\theta_j$ satisfies
\[
 \cos\theta_j=\frac{\cos\tau-z_-z_+}{R_-R_+},\qquad
 \sin\theta_j=\frac{\sin\tau\,(a_j\cdot\eta_j)}{R_-R_+},
\]
by rotating the input frame and taking inner products with the output frame. The symbols $-,+$ indicate the two ends of the step. The point on the unit circle differs from $(\cos\tau,\sin\tau)$ by $O(E_j)$, so we can choose $\theta_j=\tau+O(E_j)$. The initial state, before any half step, is horizontal. Its phase is zero modulo $\pi$. Hence, with $z=z_{m-1}$,
\begin{equation}\label{eq:phase}
 |e\cdot v_{m-1}|=\sqrt{1-z^2}\,|\sin\Phi|,\qquad
          \Phi=dt+O(\epsilon^2).
\end{equation}

Put $T=D-rE_{m-1}\ge0$ and $c=\cos t$. By \eqref{eq:loss},
\[
 1-r=O(\epsilon T),\quad \eta_m=\eta_*+O(\sqrt{\epsilon T}),\quad
 z=c+O(\epsilon^2 |c|+\sqrt{\epsilon T}).
\]
Indeed $e\cdot R_a(-t)\eta_*=ch/H$. Since $z^2\le2E_{m-1}$, we have $c=O(\epsilon)$ and $\delta=t-\pi/2=O(\epsilon)$.

The horizontal vector $\lambda$ is perpendicular to $\eta_m$, so $\lambda\cdot a=O(\sqrt{T/\epsilon})$. By reversing all states and $\lambda$ together if necessary, assume $\lambda\cdot b>0$. Write $\rho=v_m\cdot\lambda$. Then
\[
 v_m=r\lambda\times\eta_m+\rho\lambda,\qquad |\rho|=\sqrt{1-r^2}.
\]
It follows that $v_{m-1}=a+O(\epsilon+\sqrt{T/\epsilon})$ since $R_a(-t)$ fixes $a$. Equation~\eqref{eq:phase} now implies
\[
 \db(dt,\pi\ZZ)=O(\epsilon+\sqrt{T/\epsilon}),\qquad
 \Delta\le d|\delta|+O(\epsilon+\sqrt{T/\epsilon}).
\]
Here $d|\delta|$ is bounded and $z=-\delta+O(\epsilon^3+\sqrt{\epsilon T})$. Squaring and using $D\ge T+rz^2/2$ gives
\[
 D\ge T+\half\Delta^2\epsilon^2-O(\epsilon^3+\epsilon^{3/2}\sqrt T).
\]
The mixed term is at most $T/2+O(\epsilon^3)$, with the implied constant absorbed by the square estimate. This proves \eqref{eq:asymptotic}.

\section{Independent numerical enclosures}\label{sec:numerics}
For finite degrees one can certify tight intervals with integer arithmetic alone. The table gives strict brackets for all degrees $3\le n\le20$ with $n\not\equiv2\pmod4$. The final column counts the closed subintervals used to bound the whole circle through $X\in[-1,1]$.

\begin{center}
\begin{tabular}{r r r r}
\toprule
$n$ & Lower endpoint & Upper endpoint & Cells\\
\midrule
$3$ & $2.256381589993$ & $2.256381589994$ & 38\\
$4$ & $3.079201435678$ & $3.079201435679$ & 84\\
$5$ & $4.165891134426$ & $4.165891134427$ & 45\\
$7$ & $6.124157252933$ & $6.124157252934$ & 61\\
$8$ & $7.070033113094$ & $7.070033113095$ &132\\
$9$ & $8.099249854394$ & $8.099249854395$ &93\\
$11$ & $10.082693803326$ & $10.082693803327$ &124\\
$12$ & $11.056606908525$ & $11.056606908526$ &226\\
$13$ & $12.070887343480$ & $12.070887343481$ &155\\
$15$ & $14.062040320548$ & $14.062040320549$ &189\\
$16$ & $15.046666122156$ & $15.046666122157$ &360\\
$17$ & $16.055162304425$ & $16.055162304426$ &232\\
$19$ & $18.049660791521$ & $18.049660791522$ &270\\
$20$ & $19.039517015119$ & $19.039517015120$ &468\\
\bottomrule
\end{tabular}
\end{center}

For a lower bound take horizontal axes and half-angle sine and cosine from rational points on circles. All coordinates in \eqref{eq:forward} and the squared objective are rational. Only the search for these data uses floating point.

\subsection*{How to check an entire interval}
For an upper bound choose $m+1$ distinct rational nodes $r_i$ in $[-1,1]$ with $W(r_i)>0$. Denote their Lagrange polynomials by $\ell_i$. Let $b_i$ be positive integer weights, and put
\[
 T_i(X)=
 \begin{cases}
 n^2\ell_i^2+4(1-X^2)(\ell_i')^2 &(\ve=0),\\[2pt]
 \displaystyle\frac{n^2(1+X)\ell_i^2+
 (1-X)(\ell_i+2(1+X)\ell_i')^2}{1+r_i} &(\ve=1).
 \end{cases}
\]
These are four times the squared moduli of the coefficients multiplying $\sqrt{W(r_i)}q(r_i)$ in the derivative functional \eqref{eq:real}. Applying \eqref{eq:cauchy} with weights $b_i/\sum b_i$ gives
\begin{equation}\label{eq:cert}
             4|p'(\ev^{\ii t})|^2\le
        \left(\sum_i b_i\right)\sum_i T_i(X)/b_i.
\end{equation}
On each interval $[A,B]$ let $P$ be $4U^2$ minus the right side, where $U$ is the upper endpoint of a claimed bracket. The check is that every coefficient of
\[
              (1+y)^n P\left(\frac{A+By}{1+y}\right)
\]
is strictly positive. Then $P>0$ throughout $[A,B]$, including $B$ by the top coefficient. The intervals must abut and cover $[-1,1]$. The verifier uses integer products after clearing positive denominators. A second implementation recovers the actual complex polynomial as a Laurent expansion and verifies upper margins by an exact change of basis from equispaced samples.

\subsection*{Why these certificates can approximate the answer arbitrarily closely}
\begin{prop}\label{prop:complete}
For every $n\ge2$ and rational $0<L<\K_n<U$ there exist rational data of the preceding type certifying both inequalities.
\end{prop}
\begin{proof}
For the lower bound approximate a winning chain by rational directions and rational half-angle points on the circle. The squared objective is continuous. It may be kept strictly above both $L^2$ and $(n-1)^2$, so the argument in Section~\ref{sec:upper} guarantees exact degree.

For the upper bound, fix a regular time $\sin t\ne0$ and maximize $|\mathcal L q|$ as in Lemma~\ref{lem:contacts}. The defect cannot vanish identically. This is immediate in odd degree by evaluating at $-1$. In even degree a polynomial of constant modulus on the interval would be constant by its leading term, giving at most $h$. A trial $(1+\ii u X)/\sqrt{1+u^2}$ gives a larger value for small $u$ of sign opposite to $\sin t$, by the linear term in the squared modulus. Thus the maximizing $q$ has exactly $m+1$ contacts by the degree count in Lemma~\ref{lem:lift}.

Interpolate at those contacts and write $\lambda_i$ for the coefficients of the weighted values, so $4|\lambda_i|^2=T_i(X)$. The maximum equals $\sum|\lambda_i|$. Otherwise one could prescribe aligned nodal phases and shrink them slightly, interpolating a polynomial with strictly larger aligned objective and strict slack at every contact. Mixing a sufficiently small part of it into $q$ would be feasible by the compactness argument of Lemma~\ref{lem:contacts}, a contradiction.

When $X=1$, or $X=-1$ in even degree, include that endpoint among the nodes. The sum of moduli is $h$. At $X=-1$ in odd degree take the nodes $r_j=\cos(2\pi j/n)$, $0\le j\le m$. The weighted values of the centered trial $\cos(ht)$ there are $(-1)^j$. The functional at $t=\pi$ reduces to $-q(-1)/2$. Since the cardinal polynomials at $-1$ have signs $(-1)^{m-j}$, all contributions align, and their sum in modulus is again $h$.

At each $X$ the infimum of the right side of \eqref{eq:cert} over weights is therefore at most $4\K_n^2$. Use weights proportional to $|\lambda_i|$, perturbing any zeros to small positive values. By strict slack against $4U^2$, approximate nodes and weight ratios by rationals, preserving the constraints. Scale weights to integers. The resulting polynomial $P$ satisfies $P(X)>0$. At $A=B=X$ every transformed coefficient is positive, being $\binom nj P(X)$ in slot $j$. All remain positive for $A,B$ in a neighborhood of $X$. Compactness gives a finite subcover and a sufficiently fine dyadic partition subordinate to it. Use a common denominator for all node lists. This proves the assertion.
\end{proof}

\noindent This proves completeness of the format. A particular floating-point search might still fail.

\step{Finiteness of extremizers up to scalars.}
A consequence of the same contact argument is that the fixed-time norm $M(t)=\max_q|\mathcal Lq|$ is real analytic on $0<t<\pi$ for $n\ge2$. Indeed let $r$ be the vector of ordered interior contacts, keeping the forced endpoints fixed. For any such vector of distinct interior nodes let $B(t,r)=\sum_i|\lambda_i|$. No coefficient vanishes. If $\ell_i(\cos t)\ne0$ its imaginary contribution is nonzero, and at a zero the derivative of $\ell_i$ is nonzero. Thus $B$ is real analytic. It majorizes $M$ and agrees with it at the true contacts.

For a fixed optimizer $q$ at this time and nearby nodes $r'$,
\[
 B(t,r')-M(t)\ \ge\ \sum_i|\lambda_i(t,r')|
           \left(1-\sqrt{W(r'_i)}\,|q(r'_i)|\right).
\]
Here the sum also includes the endpoints used for interpolation. Every interior contact has multiplicity exactly two in the defect, so the right side dominates a positive constant times $|r'-r|^2$. The Hessian in the interior nodes is positive definite. The minimizing contacts depend continuously on time. Indeed compactness and phase-normalized uniqueness give continuity of the optimizer, and the interior double roots of the defect remain separated by the degree count and continuity of roots. The analytic implicit function theorem applied to $\nabla_r B=0$ gives local analyticity. With no interior nodes the assertion follows directly.

The endpoint norms are $h$, while the global maximum exceeds $h$. Since $M(-t)=M(t)$ by conjugation, the peak set on the circle is finite by analyticity and compactness. Each peak determines a single polynomial up to scalar. Moreover the pairs of peak points and monic extremizers form a finite semialgebraic set over $\mathbb Q$, by writing the two maxima with real and imaginary coordinates on the circle. Quantifier elimination therefore makes every coordinate algebraic.

\step{A separate quintic result.}
For $n=5$ a tighter certificate uses $y=(1+X)/2$ and nodes $a,b,1$ in $y$. Denote the squared magnitudes of the three weighted derivative coefficients by $G_i(a,b,y)$. A rational box isolates a stationary point of $\sum_i\sqrt{G_i}$. The two node equations give the contacts of an extremizer. Stationarity in the angle forces a double zero of the upper bound minus the squared derivative estimate. The separate proof and its integer verifier give
\[
   4.16589113442689117705924<\K_5<4.16589113442689117705925 .
\]
\href{https://github.com/DamienHarry/rahman-constants/blob/v1.1.0/papers/supplementary-proofs.pdf}{Supplement~B} gives the algebraic specification and all equality cases. These interval computations serve as checks on the interpretation and scale of the main result. The proof of Theorem~\ref{thm:main} uses none of them.

\section{Proof verification and numerical certificates}\label{sec:provenance}
The formal source is organized by mathematical role. Starting from the \code{Lean} directory, the following files locate the main assertions.

\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.60\linewidth}@{}}
\toprule
File or directory & Mathematical role\\
\midrule
\code{Rahman.lean} & Formula, sharp ratio for every positive degree, exact cases and bounds.\\
\code{Check.lean} & Coefficient version, least constant, three-variable rational specification and axiom reports.\\
\code{Rah/} & Both directions of centering, derivative norm, compactness, contacts, defect and coefficient reversal.\\
\code{Flow/} & Spherical completion and product, upper and lower estimates, rigidity, transport and stationarity.\\
\code{Shoot/} & Signed integral, singular branch, rational recurrence and recovery on the two open charts.\\
\code{Exact/} & Formal partials, algebraic derivations, uniform polynomial for critical values and finite selection.\\
\code{Sharp/} & Attainment at exact degree, norm quotient and explicit low-degree proofs.\\
\bottomrule
\end{tabular}
\end{center}

The \href{https://github.com/DamienHarry/rahman-constants/tree/v1.1.0}{source archive}
uses Lean 4.36.0 and Mathlib revision \code{fc4f59e5}.
Its entry file checks 26 declarations across 72 source modules.
A separate build combines the modules into a single file.
The \href{https://github.com/DamienHarry/rahman-constants/blob/v1.1.0/VERIFY.md}{verification guide}
gives both build commands and the identifiers of the two proof exports
checked with a second kernel. The additional Lean files verify fixed-time uniqueness with the complex derivative fixed, algebraicity of $\K_n$, the explicit estimate in Section~\ref{sec:constant} and its limit. The key conclusions are stated over $\CC$ and $\RR$. The two circle extrema are taken independently. The variable $n$ in the main theorem is unrestricted except for $n\ge1$. The comparison at $n=1$ follows from $p(z)=c(1+z)$.

\step{Scope.}
For $n\ge3$ with $n\not\equiv2\pmod4$, the verified answer is the square root of the
largest critical value across the two charts. The rational expressions
are constructed by closure using explicit real-coordinate recurrences.
This proof of the selection rule requires no elimination solver.
To compute a particular value by elimination one must also test real feasibility in \eqref{eq:project}.
The phase refinement, the complexity estimates, the classification and analyticity arguments, and the interval certificates have separate proofs or computations.

\medskip
\noindent\textsf{\color{greenblue}\bfseries Reading the verification package}\par
\noindent
\href{https://github.com/DamienHarry/rahman-constants/blob/v1.1.0/code/check_bounds.py}{\code{code/check_bounds.py}} checks all 14 rows of the table. \href{https://github.com/DamienHarry/rahman-constants/blob/v1.1.0/companion/quintic/certificate.py}{\code{companion/quintic/certificate.py}} checks the tighter enclosure in degree five.
The \href{https://github.com/DamienHarry/rahman-constants/blob/v1.1.0/code/test_shoot.py}{chart tests} include the exact degree-four calculation in Section~\ref{sec:small}.\par
\medskip
\noindent\textsf{\color{greenblue}\bfseries The explicit error in the supplementary Lean proof}\par
\smallskip
\noindent In \code{PhaseTrial.lean} and \code{PhaseBounds.lean}, take the trial of Section~\ref{sec:phase}, with $dt_0=\pi\lfloor n/4\rfloor$, $c=\cos t_0$, $s=\sin t_0$, $k=h-2$, $g=1/H$, $a=h/H$. Its signed loss from $d+H$ is exactly
\[
 (1+g)(1-s)+c^2\big\{[(k+1)a+2s+(2-k)gs](1-s)
                  +k(1-s)^2+k(1-a)s\big\}.
\]
Since $d^2(1-s)\le2$, $d\ge2$ and $h(1-a)\le1$, the three terms in braces are at most $5,1,1$, respectively. Thus $d+H-\K_n\le16(1-s)\le32/d^2\le512/n^2$. For $u=H-h$ one has $u^2+nu=1$ and $0<u<1/n$. Adding $1/n-u=u^2/n$ proves the stated $513/n^2$ estimate.

\end{document}